\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,fancyvrb}
\usepackage[T1]{fontenc}
\usepackage{newunicodechar}
\usepackage[title]{appendix}
\usepackage{tikz}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{∨}{\ensuremath{\vee}}
\newunicodechar{≠}{\ensuremath{\ne}}
\newunicodechar{≤}{\ensuremath{\le}}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Newton polygons of sums of products of collinear polynomials},pdfauthor={Peter Graham}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{theoremAB}{Theorems A and B}
\newtheorem*{theoremC}{Theorem C}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\DeclareMathOperator{\Newt}{Newt}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\title{Newton polygons of sums of products of collinear polynomials}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{November 29, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.24660673}\\
\small Lean development: \url{https://github.com/6/clank-lab/tree/collinear-newton-polygons-v1/results/collinear-newton-polygons/lean}}
\begin{document}
\maketitle
\begin{abstract}
The Newton polygon of a polynomial in two variables is the convex hull of
the exponent pairs of its nonzero terms. Call a polynomial collinear if
these pairs lie on one line, as for binomials. Over any field, if two
products each have $m$ collinear factors, the Newton polygon of their sum
has at most $60m+2$ vertices, whatever the number of terms, and at most
$8m(m+1)+2$, smaller for $1\le m\le6$. The linear order is optimal: for
$m\ge1$ a product of $m$ binomials in pairwise non-parallel directions,
plus a zero second product, has $2m$ vertices. If every factor lies on a line parallel to one of two fixed
directions, a sum of $k$ products has at most $4k$ vertices, which is
attained. Koiran, Portier, Tavenas and Thomassé conjectured a bound
polynomial in $k$, $m$ and $t$ for sums of $k$ products of $m$ polynomials
with at most $t$ terms; a much weaker bound for all such sums with large $kmt$
would show, in characteristic zero, that the permanent has no
polynomial-size arithmetic circuits. Their bound $O(kt^{2m/3})$, for
$m\ge2$, is exponential in $m$ even for binomials. Lean checks the bounds
for the support points exposed by integer weights, that is, where a linear
function with integer coefficients is uniquely minimal; a short lemma,
proved by hand, shows that these are the vertices.

This work has not yet been reviewed by experts. The proofs, the Lean
formalization and the text were produced by AI models (from OpenAI and
Anthropic), working under the author's direction.
\end{abstract}
\medskip


\section{Introduction}

\subsection{Main results}
Let $K$ be a field and $L=K[x^{\pm1},y^{\pm1}]$, the Laurent polynomials,
which allow negative integer exponents. Write $X^p=x^{p_1}y^{p_2}$ for
$p\in\Z^2$. The support $\supp F$ of $F=\sum_pc_pX^p\in L$ is the set of
$p$ with $c_p\ne0$, and $\Newt(F)=\conv(\supp F)\subset\R^2$; the zero
polynomial has empty support and no vertices, a nonzero monomial one. A Laurent polynomial $f$ is \emph{collinear}
if $\supp f$ lies on one line, that is, $\supp f\subseteq a+\Z d$ for some
$a,d\in\Z^2$; monomials, $0$, binomials and $3+x^2y-x^6y^3$ are examples.

\begin{theoremAB}
Let $m\ge0$, let $f_1,\dots,f_m,g_1,\dots,g_m\in L$ be collinear, and let
$F=f_1\cdots f_m+g_1\cdots g_m$. Then $\Newt(F)$ has at most $60m+2$
vertices \textup{(Theorem B)} and at most $8m(m+1)+2$ vertices
\textup{(Theorem A)}.
\end{theoremAB}

\newpage
\begin{theoremC}
Let $u,v\in\Z^2$ be linearly independent and $k,m_1,\dots,m_k\ge0$
integers. For $1\le i\le k$ let $P_i$ be a product of $m_i$ Laurent
polynomials, each supported on a line parallel to $u$ or on a line
parallel to $v$, and let
\[F=P_1+\dots+P_k.\]
Then $\Newt(F)$ has at most $4k$ vertices.
\end{theoremC}

Empty products are $1$, empty sums $0$, and zero factors are allowed. No
bound depends on the field, the degrees or the number of terms; padding with the factor~$1$ covers products of unequal length. For $1\le m\le6$ Theorem~A gives the smaller
number. For $m=0$, $F=1+1$ has at most one vertex; for $m\ge1$ the proofs
give $8m(m+1)$ and $48m+4$; the theorems state the bounds proved in Lean. The Newton polygon of a product is the
Minkowski sum of those of its factors (the set of sums of one point from
each), so for $m\ge1$ a product of $m$ binomials in pairwise non-parallel
directions has exactly $2m$ vertices. Taking one factor of the second
product to be $0$ makes it a case of Theorem~B, whose linear order is
therefore optimal. Theorem~C is attained for every $k\ge1$
(Proposition~\ref{prop:sharpC}). A polygon has at most as many edges as
vertices, so these are also edge bounds.

Lean checks the three bounds for the points of $\supp F$ exposed by an
integer weight (Section~\ref{sec:lean}); Lemma~\ref{lem:vertex}, proved by
hand, shows that these are the vertices.

\subsection{Background}
Koiran, Portier, Tavenas and Thomassé~\cite[Conjecture~1]{KPTT} conjectured
that there is a polynomial $p$ such that for every
$f=\sum_{i=1}^k\prod_{j=1}^mf_{ij}$ whose factors have at most $t$
monomials, $\Newt(f)$ has at most $p(kmt)$ edges: the
\emph{$\tau$-conjecture for Newton polygons}. By~\cite[Theorem~1]{KPTT},
if for some constant $c<2$ every such $f$ with $kmt$ sufficiently large has
at most $2^{(m+\log kt)^c}$ edges, then the permanent
$\sum_\pi\prod_ix_{i,\pi(i)}$ has no polynomial-size arithmetic circuits over a field of characteristic zero, and
by~\cite[Remark~1]{KPTT} over one of positive characteristic other than
two. Koiran et
al.\ relate the conjecture to the $\tau$-conjecture of Shub and
Smale~\cite{SS} (Smale's fourth problem~\cite{Smale}) and to Koiran's real
$\tau$-conjecture~\cite[Conjecture~3]{Koiran11}, which implies the $\tau$-conjecture
for Newton polygons of real (and, by the proof, complex) polynomials
(Hrubeš~\cite[Proposition~4]{Hrubes}). Theorems A--C settle two restricted
cases: collinear factors with $k=2$, and factors in two fixed directions.

As the permanent lies in Valiant's class VNP, the conjecture thus implies
VP${}\ne{}$VNP in characteristic zero. In November 2026 AI-assisted groups
at Anthropic~\cite{AnthropicVP} and OpenAI~\cite{OpenAIVP} posted
unrefereed, Lean-checked proofs of VP${}\ne{}$VNP. No converse is known,
so the $\tau$-conjecture for Newton polygons remains open as a stronger
statement; our restricted results are not a route to VP${}\ne{}$VNP.

Without cancellation, $\Newt(f)$ is the convex
hull of the Newton polygons of the $k$ products, each with at most $mt$
vertices, so $\Newt(f)$ has at most $kmt$
vertices~\cite[Section~2]{KPTT}; for collinear factors the same argument
gives $2km$. Hrubeš and Yehudayoff derive the bound $kmt$ for factors with
nonnegative real coefficients from their lower bound for monotone
formulas~\cite[Theorem~33 and Remark~48]{HY}. Theorems A--C allow cancellation. For $m\ge2$ Koiran et al.\
prove that ``The Newton polygon of $f$ has $O(k.t^{2m/3})$
edges''~\cite[Theorem~6]{KPTT}, from their Theorem~5 for two factors, using
the theorem of Eisenbrand, Pach, Rothvoß and Sopher~\cite[Theorem~1]{EPRS} on convexly
independent subsets of Minkowski sums (sets all of whose points are
vertices of their convex hull). Their Proposition~1, which arose from a
discussion with Mark Braverman and was improved by an anonymous referee,
shows that this tool alone cannot give
polynomial bounds, and its grids are already sums of supports of collinear
polynomials (Appendix~\ref{app:background}); our proofs therefore use the
coefficients.

For $fg+1$, Theorem~7 in the appendix of~\cite{KPTT} gives at most $t+1$
edges when $f$ and $g$ share a support of $t$ monomials and, if they have
a constant term, no extremal point of the rest has its double in the
support; Theorems A and B need collinear factors instead. Aufort's internship report, supervised by Koiran, proves
the bound $|{\operatorname{Mon}}(f)|+17|{\operatorname{Mon}}(g)|$ when the
monomials of $f$ are in convex position~\cite[Théorème~13 and its
proof]{Aufort}. Koiran's 2025 lecture~\cite{Koiran25} credits Karthik~C.S.\ and William
Aufort with an unpublished $O(t)$ bound when both supports are in convex
position, and asks whether $fg+1$ has a linear bound
(Appendix~\ref{app:background}). Koiran, Portier and Rojas~\cite[Corollary~1.5]{KPR} and
Tulsyan~\cite{Tulsyan,TulsyanReview} bound the root valuations of sums of
two products of univariate polynomials: the valuations are the negatives
of the lower slopes of a univariate polygon whose second coordinate is the
coefficient valuation
(Appendix~\ref{app:background}).

\subsection{What is new}
For two products of $m\ge2$ binomials, Theorem~6 of~\cite{KPTT} gives
$O(2^{2m/3})$ edges. Theorems~A and~B give a bound
linear in $m$ for two products of collinear factors, independent of~$t$,
and Theorem~C gives $4k$ for every $k$ when only two directions occur. In
particular, for collinear $f_1,\dots,f_m$, $\Newt(f_1\cdots f_m+1)$ has at
most $60m+2$ vertices (take $g_1=\dots=g_m=1$), the collinear case of
the question of Koiran et al.~\cite[Section~5]{KPTT} for the maximum
number of edges of $\Newt(f_1\cdots f_m+1)$.

\textbf{Proof idea.} Each vertex of $\Newt(F)$ is the unique point of
$\supp F$ minimizing $\ip wp=w_1p_1+w_2p_2$ for some weight $w$. The
signs of $\ip wd$ over the factor directions $d$ determine the lowest
exponents $A$ and $B$ of the two products; if their terms do not cancel,
the vertex is $A$ or $B$. If they cancel, the two lowest terms share
the exponent $A$; factor out $X^A$, normalize each factor to constant
term~$1$, and, for each oriented direction $u$, compare the
products of the normalized factors of the two products in direction $u$.
The first multiple of $u$ at which their coefficients differ is the
\emph{mark} of~$u$, and the vertex is $A$ plus the mark of least positive
weight (Lemma~\ref{lem:mark}). The marks do not depend on $w$. Theorem~A multiplies the numbers of sign patterns and marks;
Theorem~B rotates $w$ once and counts the changes of sign pattern and
winning mark. For Theorem~C, each product has a coefficient matrix of rank
at most one in coordinates along the two directions, and the support of a
rank-$\rho$ matrix has at most $4\rho$ hull vertices.

\section{Preliminaries}

For $w,p\in\R^2$ the \emph{$w$-weight} of $p$ is $\ip wp$. A point $p$ of a
finite set $S\subset\Z^2$ is \emph{exposed} by $w$ if $\ip wp<\ip wq$ for
every $q\in S\setminus\{p\}$.

\begin{lemma}\label{lem:vertex}
Let $S\subset\Z^2$ be finite and $p\in S$. Then $p$ is a vertex of
$\conv S$ if and only if $p$ is exposed by some $w\in\Z^2$. The set of
$w\in\R^2$ exposing $p$ is open.
\end{lemma}

Its routine proof is in Appendix~\ref{app:routine}.

A vector of $\Z^2$ is \emph{primitive} if it is nonzero and its coordinates
have greatest common divisor $1$; a line through the origin and a nonzero
lattice point carries two, differing by sign. If $u$ is primitive then $\R u\cap\Z^2=\Z u$ (by
Bézout), so a set of lattice points on a line parallel to $u$ lies in
$p+\Z u$ for each of its points $p$. Hence a nonzero collinear $h$ with at
least two terms has $\supp h\subseteq a+\Z d$ for a primitive $d$, unique
up to sign; for a monomial every $d$ works. In Sections~\ref{sec:AB}
and~\ref{sec:C} we fix such a primitive $d_h$ for each nonzero factor~$h$.

\section{Two products: proof of Theorems A and B}\label{sec:AB}

Let $P=f_1\cdots f_m$, $Q=g_1\cdots g_m$ and $F=P+Q$. If $P=Q=0$ then $F=0$
has no vertices, and for $m=0$, $F=1+1$ has at most one. Let $m\ge1$, and
let $H$ be the list of the nonzero factors, at most $2m$. Call $w\in\R^2$
\emph{admissible} if $\ip w{d_h}\ne0$ for every $h\in H$, and let its
\emph{sign vector} be $\sigma(w)=(\operatorname{sign}\ip w{d_h})_{h\in H}$.
By Lemma~\ref{lem:vertex}, every vertex of $\Newt(F)$ is exposed by an
admissible integer $w$, since the exposing set is open and the
non-admissible $w$ lie on finitely many lines.

\begin{lemma}[Sectors]\label{lem:sectors}
At most $4m$ sign vectors occur.
\end{lemma}

\begin{proof}
The lines $\ip w{d_h}=0$ are at most $2m$ distinct lines through the
origin. If there are $r\ge1$ of them, they cut the rest of the plane into
$2r$ open convex sectors, and $\sigma$ is constant on each. If $r=0$ there is one sign vector.
\end{proof}

\textbf{Lowest terms.} Fix an admissible $w$. A nonzero factor $h$ has a
unique $w$-lowest exponent $e_h$, because $\ip w\cdot$ is strictly
monotone along the line $a+\Z d_h$. Let $u_h=\pm d_h$ be oriented so that
$\ip w{u_h}>0$. Then
\[
h=c_hX^{e_h}\varphi_h,\qquad \varphi_h=1+\sum_{n\ge1}a_{h,n}X^{nu_h},
\qquad c_h\ne0 .
\]
If $P\ne0$, then $P=\alpha X^A\Pi$ with $\alpha=\prod c_{f_j}\ne0$,
$A=\sum e_{f_j}$ and $\Pi=\prod\varphi_{f_j}$; every exponent of $\Pi$
other than $0$ has positive weight, so $\alpha X^A$ is the unique lowest
term of $P$. Likewise $Q=\beta X^B\Psi$ if $Q\ne0$. These data depend on
$w$ only through $\sigma(w)$; we write $A(\sigma)$ and $B(\sigma)$.

\textbf{One product.} If exactly one of $P,Q$ is zero, say $Q=0$, then
$F=P$, and the vertex exposed by an admissible $w$ is $A(\sigma(w))$. By
Lemma~\ref{lem:sectors} there are at most $4m$ vertices, within both
bounds. From now on $P\ne0\ne Q$, so every factor is nonzero.

\textbf{Marks.} Let $u\in\Z^2$ be primitive. For a factor $h$ with
$d_h=\pm u$, let $a$ be the point of $\supp h$ with $\supp
h\subseteq a+\Z_{\ge0}u$, and let $\varphi_h^u$ be $h$ divided by its term
at $a$; so $\varphi_h^u$ is $1$ plus terms $X^{nu}$ with $n\ge1$. Let
$\Phi_u$ be the product of the $\varphi_{f_j}^u$ over the $f_j$ with
$d_{f_j}=\pm u$, and $\Psi_u$ the product of the $\varphi_{g_j}^u$ over the
$g_j$ with $d_{g_j}=\pm u$. Both lie in $K[X^u]$, have constant term~$1$,
and do not depend on~$w$. For every admissible $w$ with $\ip wu>0$, the
factors with $u_h=u$ are those with $d_h=\pm u$, and
$\varphi_h=\varphi_h^u$ for them. If $\Phi_u\ne\Psi_u$, let $\kappa_u\ge1$
be the least $n$ at which the coefficients of $X^{nu}$ in $\Phi_u$ and
$\Psi_u$ differ, and call the displacement $\mu_u=\kappa_uu$ the
\emph{mark} of $u$. Let $M$ be the set of marks. Each of the at most $2m$
lines $\R d_h$ carries two primitive directions, so $|M|\le4m$. A mark
$\mu_u$ has $\ip w{\mu_u}>0$ if and only if $\ip wu>0$.

\begin{lemma}[The exposed exponent after cancellation]\label{lem:mark}
Let $w$ be admissible, $\sigma=\sigma(w)$, and let $w$ expose a point $p$
of $\supp F$. Then $p=A(\sigma)$, or $p=B(\sigma)$, or $p=A(\sigma)+\mu$,
where $\mu$ is the unique mark of least $w$-weight among the marks of
positive $w$-weight.
\end{lemma}

\begin{proof}
If $A\ne B$, the lowest terms $\alpha X^A$ and $\beta X^B$ of $P$ and $Q$
are distinct monomials. If $\ip wA<\ip wB$, every other monomial of $F$
has weight larger than $\ip wA$ and the coefficient of $X^A$ in $F$ is
$\alpha\ne0$, so $p=A$; symmetrically $p=B$ if $\ip wB<\ip wA$. Equal
weights are impossible, as $X^A$ and $X^B$ would both have the least
weight in $F$.

If $A=B$ and $\alpha+\beta\ne0$, then $p=A$.

If $A=B$ and $\alpha+\beta=0$, then $F=\alpha X^A(\Pi-\Psi)$. Let
$u_1,\dots,u_s$ be the distinct directions $u_h$, so that
$\Pi=\prod_l\Phi_{u_l}$ and $\Psi=\prod_l\Psi_{u_l}$ (monomial factors
have $\varphi_h=1$). Telescoping,
\[
\Pi-\Psi=\sum_{i=1}^sT_i,\qquad
T_i=\Bigl(\prod_{l<i}\Psi_{u_l}\Bigr)\bigl(\Phi_{u_i}-\Psi_{u_i}\bigr)
\Bigl(\prod_{l>i}\Phi_{u_l}\Bigr).
\]
If $\Phi_{u_i}=\Psi_{u_i}$ then $T_i=0$. Otherwise $\Phi_{u_i}-\Psi_{u_i}$
has the unique lowest term $\gamma_iX^{\mu_{u_i}}$ with $\gamma_i\ne0$, and
the other factors of $T_i$ are $1$ plus terms of positive weight, so
$\gamma_iX^{\mu_{u_i}}$ is the unique lowest term of $T_i$. Since
$p\in\supp F$, we have $\Pi\ne\Psi$, so some $T_i$ is nonzero. Let
$\lambda$ be the least weight of the marks $\mu_{u_i}$ with $T_i\ne0$.
The part of $\Pi-\Psi$ of weight $\lambda$ is $\sum\gamma_iX^{\mu_{u_i}}$
over the $i$ with $\ip w{\mu_{u_i}}=\lambda$, and nothing has smaller
weight. No two $u_i$ are opposite, so these marks lie on distinct rays
from the origin, are distinct points, and none of the $\gamma_i$ cancel.
As $w$ exposes $p$, exactly one mark attains $\lambda$, and $p=A+\mu$ for
it. The marks of positive $w$-weight are exactly the $\mu_u$ with
$\ip wu>0$, that is, the marks $\mu_{u_i}$ that occur here.
\end{proof}

Example~\ref{ex:fig} in Appendix~\ref{app:example} illustrates the lemma.

\begin{proof}[Proof of Theorem~A]
By the cases above we may take $m\ge1$ and $P\ne0\ne Q$. By
Lemma~\ref{lem:mark}, a vertex exposed by an admissible $w$ lies in
$C(\sigma)=\{A(\sigma),B(\sigma)\}\cup\{A(\sigma)+\mu_u:\mu_u\in M,\
\ip wu>0\}$, and this set depends only on $\sigma=\sigma(w)$. For fixed
$\sigma$ the oriented directions $u$ with $\ip wu>0$ are one orientation
of each of at most $2m$ lines, so $|C(\sigma)|\le2m+2$. By
Lemma~\ref{lem:sectors} the number of vertices is at most
$4m(2m+2)=8m(m+1)$.
\end{proof}

For Theorem~B, still with $m\ge1$ and $P\ne0\ne Q$, we count the pairs
(sign vector, winning mark) along the circle of weights. Call $w$ \emph{generic} if it is admissible,
$w_1\ne0$, and the marks have pairwise distinct $w$-weights. The
non-generic $w$ lie on finitely many lines, so by Lemma~\ref{lem:vertex}
every vertex is exposed by a generic $w$. For generic $w$ let $\mu(w)$ be
the mark of least weight among those of positive weight, if there is one,
and let $\mathcal P$ be the set of pairs $(\sigma(w),\mu(w))$ over generic
$w$ for which $\mu(w)$ exists. By Lemma~\ref{lem:mark} every vertex lies in
\[
E\cup\{A(\sigma)+\mu:(\sigma,\mu)\in\mathcal P\},\qquad
E=\{A(\sigma),B(\sigma):\sigma\text{ a sign vector}\}.
\]

\begin{lemma}[Counting pairs of signs and marks]\label{lem:charts}
$|\mathcal P|\le8|M|+8m+4$.
\end{lemma}

\begin{proof}
Every generic $w$ is $|w_1|(\varepsilon,t)$ with $\varepsilon=\pm1$ and
$t=w_2/|w_1|\in\R$, and scaling by $|w_1|$ changes neither $\sigma$ nor
$\mu$. Fix $\varepsilon$; we show that at most $4|M|+4m+2$ pairs arise
from generic $w_t=(\varepsilon,t)$, assuming some do. For $x\in\Z^2$ the weight $\ell_x(t)=\ip{w_t}x=\varepsilon
x_1+tx_2$ is affine in~$t$. Choose one parameter for each such pair and
list them as $t_0<t_1<\dots<t_N$; consecutive parameters give distinct
pairs. Call the index $i<N$ a \emph{change of} a quantity if the quantity
differs at $t_i$ and $t_{i+1}$.

First, each coordinate $\operatorname{sign}\ell_{d_h}(t)$ of the sign
vector changes at most once as $t$ increases, so the sign vector has at
most $2m$ changes.

Next, let $M^+=\{x\in M:x_2\ge0\}$ and $M^-=\{x\in M:x_2<0\}$, and let
$\mu^\pm(t)$ be the mark of least weight among the marks in $M^\pm$ of
positive weight, or ``none''. We claim that each change of $\mu^+$ is the
first win of its new value or the last win of its old value, either being
a mark; so $\mu^+$ has at most $2|M^+|$ changes. For $x\in M^+$, $\ell_x$
is nondecreasing, so a mark of positive weight keeps it. Suppose $\mu^+$
changes at $i$, from $x$ to $y$. Then $y$ is a mark: either $x$ is
``none'', or $x$ keeps positive weight. If $\ell_y(t_i)\le0$, then $y$ had
nonpositive weight at every earlier parameter and so wins for the first
time at $t_{i+1}$. Otherwise $y$ has positive weight at $t_i$, so $x$ is a
mark, $\ell_x(t_i)<\ell_y(t_i)$ and $\ell_y(t_{i+1})<\ell_x(t_{i+1})$. The
affine function $\ell_x-\ell_y$ changes sign from negative to positive, so
it stays positive for $t\ge t_{i+1}$, and as $y$ keeps positive weight,
$x$ never wins again. This proves the claim. Replacing $t$ by $-t$ gives
at most $2|M^-|$ changes of $\mu^-$.

Finally, $\mu(t)$ is whichever of $\mu^+(t)$ and $\mu^-(t)$ is a mark of
smaller weight. Let $\mathcal B$ be the set of indices that are changes of
the sign vector, of $\mu^+$ or of $\mu^-$, so $|\mathcal B|\le2m+2|M|$.
Two consecutive indices $i,i+1$ cannot both lie outside $\mathcal B$.
Otherwise $\sigma$, $x=\mu^+$ and $y=\mu^-$ are the same at $t_i$,
$t_{i+1}$ and $t_{i+2}$. If $x$ or $y$ is ``none'', then $\mu$ is the
other at all three parameters. If both are marks, the winner is decided by
the sign of the affine function $\ell_x-\ell_y$, which changes at most
once. Either way two consecutive parameters give the same pair, which is
impossible. Hence $N\le2|\mathcal B|+1$ and $N+1\le4|M|+4m+2$. Adding the
two values of $\varepsilon$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~B]
By the cases above we may take $m\ge1$ and $P\ne0\ne Q$.
Lemma~\ref{lem:sectors} gives $|E|\le8m$, and with
Lemma~\ref{lem:charts} and $|M|\le4m$ the number of vertices is at most
$8m+8|M|+8m+4\le48m+4\le60m+2$.
\end{proof}

\section{Two directions: proof of Theorem C}\label{sec:C}

In coordinates along the two directions, each product in a coset of
$\Z u+\Z v$ has a coefficient matrix of rank at most one, so the products in
one coset sum to a matrix of rank at most their number. A finitely
supported function $C:\Z\times\Z\to K$ is a matrix with rows indexed by
$r$ and columns by $s$, of finite rank.

\begin{lemma}\label{lem:matrix}
If $C:\Z^2\to K$ has finite support and rank $\rho$, then $\conv(\supp C)$
has at most $4\rho$ vertices.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:vertex}, every vertex is exposed by some $w$ with
$w_1\ne0\ne w_2$, so by a $w$ in one of the four open quadrants. The
reflections $(r,s)\mapsto(\pm r,\pm s)$ preserve rank and vertices, so it
suffices to show that at most $\rho$ vertices are exposed by weights with
$w_1,w_2>0$. Let $p_i=(r_i,s_i)$, $1\le i\le N$, be such vertices, with
$p_i$ exposed by $w^{(i)}$. No two are comparable coordinatewise: if
$p_i\le p_j$ with $i\ne j$, then $\ip{w^{(j)}}{p_i}\le\ip{w^{(j)}}{p_j}$,
contradicting that $w^{(j)}$ exposes $p_j$. So after sorting,
$r_1<\dots<r_N$ and $s_1>\dots>s_N$. For $i<j$,
\[
\ip{w^{(i)}}{(r_i,s_j)}<\ip{w^{(i)}}{(r_i,s_i)}=\ip{w^{(i)}}{p_i},
\]
so $(r_i,s_j)\notin\supp C$. The $N\times N$ submatrix
$\bigl(C(r_i,s_j)\bigr)_{i,j}$ is therefore triangular with nonzero
diagonal, and $N\le\rho$.
\end{proof}

\begin{proof}[Proof of Theorem~C]
Let $F=P_1+\dots+P_k$. A line parallel to $u$ is parallel to the primitive
vector on $\R u$, so we may assume $u$ and $v$ primitive. By
Section~2, a nonzero factor on a line parallel to $u$ is
$X^a\varphi(X^u)$ for a univariate Laurent polynomial $\varphi$, and
similarly for $v$. Collecting factors, each nonzero product is
$P_i=X^{A_i}G_i(X^u)H_i(X^v)$ with $A_i\in\Z^2$ and univariate Laurent
polynomials $G_i,H_i$; dropping the zero products only lowers $k$. Let
$\Lambda=\Z u+\Z v$. Products with $A_i$ in different cosets of $\Lambda$
have supports in different cosets, so they cannot cancel: $\supp F$ is the
disjoint union of the supports of the partial sums $F_\kappa$ of the
$k_\kappa$ products with $A_i$ in the coset $\kappa$. A vertex of $\Newt(F)$
in $\supp F_\kappa$ is exposed in the subset $\supp F_\kappa$, so it is a
vertex of $\Newt(F_\kappa)$. In the coset $\kappa$ choose a base point $B$
and write $A_i=B+a_iu+b_iv$. Then
\[
F_\kappa=X^B\sum_iG_i'(X^u)H_i'(X^v),\qquad G_i'(z)=z^{a_i}G_i(z),\quad
H_i'(z)=z^{b_i}H_i(z),
\]
so $\supp F_\kappa=B+\ell(\supp C)$ for the injective linear map
$\ell(r,s)=ru+sv$ and the matrix $C(r,s)=\sum_iG_i'[r]H_i'[s]$, where
$G[r]$ is the coefficient of $z^r$. As a sum of $k_\kappa$ matrices of rank
at most one, $C$ has rank at most $k_\kappa$. The invertible affine map
$p\mapsto B+\ell(p)$ of $\R^2$ carries $\conv(\supp C)$ onto
$\Newt(F_\kappa)$ and preserves vertices, so by Lemma~\ref{lem:matrix}
$\Newt(F_\kappa)$ has at most $4k_\kappa$ vertices. Summing over cosets
gives $4k$.
\end{proof}

\begin{proposition}\label{prop:sharpC}
For $k\ge1$ and an integer $N>k^2$, the Newton polygon of
$F=\sum_{i=1}^k(x^{-i}+x^i)(y^{-(N-i^2)}+y^{N-i^2})$, whose factors are
parallel to $(1,0)$ or $(0,1)$, has exactly $4k$ vertices over every
field.
\end{proposition}

The proof is in Appendix~\ref{app:routine}.

\section{Formal verification}\label{sec:lean}

Lean checks the three upper bounds for the number of exponents exposed by
an integer weight: \texttt{IsVertex S p} says that $p\in S$ and some
$w\in\Z^2$ exposes $p$, and \texttt{numVertices F} counts such points of
$\supp F$; by Lemma~\ref{lem:vertex}, proved by hand, this is the number of
vertices of $\Newt(F)$. In Lean~4~\cite{Lean4} with
Mathlib~\cite{Mathlib}, \texttt{Challenge.lean} imports only Mathlib,
defines these and \texttt{IsCollinear} and \texttt{IsParallelTo}
(Appendix~\ref{app:repro}), and states the theorems; \texttt{Checks.lean}
proves them from \texttt{TauNewton.claim}, \texttt{claimB} and
\texttt{claimC}, and checks with \texttt{\#guard\_msgs} that each uses
only the axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. For all fields $K$ the statements are:

{\footnotesize
\begin{verbatim}
-- Theorem A
∀ (m : ℕ) (f g : Fin m → AddMonoidAlgebra K (ℤ × ℤ)),
  (∀ j, IsCollinear (f j)) → (∀ j, IsCollinear (g j)) →
  numVertices (∏ j, f j + ∏ j, g j) ≤ 8 * m ^ 2 + 8 * m + 2
-- Theorem B: the same, ≤ 60 * m + 2
-- Theorem C
∀ (u v : ℤ × ℤ), u.1 * v.2 - u.2 * v.1 ≠ 0 →
  ∀ (k : ℕ) (m : Fin k → ℕ) (f : (i : Fin k) → Fin (m i) → AddMonoidAlgebra K (ℤ × ℤ)),
    (∀ i j, IsParallelTo (f i j) u ∨ IsParallelTo (f i j) v) →
    numVertices (∑ i, ∏ j, f i j) ≤ 4 * k
\end{verbatim}
}

Here \verb|8 * m ^ 2 + 8 * m + 2| is $8m(m+1)+2$, and \texttt{IsParallelTo
f u} says $\supp f\subseteq a+\Z u$ for some $a$. For independent $u,v$ the
primitive vectors $u_0,v_0$ on $\R u$ and $\R v$ are independent, and by
Section~2 a factor supported on a line parallel to $u$ satisfies
\texttt{IsParallelTo f u}$_0$ (an empty support satisfies it with any
base point), so the formal Theorem~C for $u_0,v_0$ gives
Theorem~C. The sharpness examples are not formalized. Exports of
\texttt{TauNewton.claim}, \texttt{claimB} and \texttt{claimC} were also
replayed with the independent Lean kernel checker nanoda, which accepted
them. Appendix~\ref{app:repro} gives the commands that rebuild the Lean development.

\begin{appendices}
\section{Two routine proofs}\label{app:routine}

\begin{proof}[Proof of Lemma~\ref{lem:vertex}]
The set of exposing $w$ is defined by finitely many strict linear
inequalities, so it is open. If $S=\{p\}$, then $p$ is a vertex and every
$w$ exposes it. Let $S$ have another point. If $w$ exposes $p$, then every
point of $\conv(S\setminus\{p\})$ has larger $w$-weight than $p$, so $p$ is
not a convex combination of other points of $S$, and $p$ is a vertex.
Conversely, if $p$ is a vertex, then $p\notin\conv(S\setminus\{p\})$, a
nonempty compact convex set, and strict separation gives a real $w$
exposing $p$. The exposing set is open and nonempty, so it contains a
rational vector, and a positive multiple of it lies in~$\Z^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sharpC}]
The $4k$ points $(\pm i,\pm(N-i^2))$ are distinct and each occurs in one
product only, with coefficient $1$, so they form $\supp F$. The dot
product with $(2i,1)$ is $N+i^2$ at $(i,N-i^2)$. At the points
$(j,N-j^2)$ with $j\ne i$ it is $N+i^2-(i-j)^2$, at the points
$(-j,N-j^2)$ it is $N-j^2-2ij<N$, and at the points $(\pm j,-(N-j^2))$ it
is at most $2ij+j^2-N=2j^2-(i-j)^2-N\le2k^2-N<N$. So the dot product with
$(2i,1)$ is uniquely maximized at $(i,N-i^2)$, and $(-2i,-1)$ exposes this
point. The reflections $(r,s)\mapsto(\pm r,\pm s)$ handle the other three.
\end{proof}

\section{An example of cancellation}\label{app:example}

\begin{example}\label{ex:fig}
Over $\Q$, let $P=(1+x)(1-xy^{-1})(1+2x^2y)$ and
$Q=-(1+2x)(1-xy^{-1})(1+x^2y)$. Then $F=P+Q=-x+x^2y^{-1}+x^2y-x^3$, and
two vertices of $\Newt(F)$, $(1,0)$ and $(3,0)$, are not vertices of
$\conv(\supp P\cup\supp Q)$ (Figure~\ref{fig:example}). For $w=(2,1)$ the
lowest terms $X^{(0,0)}$ and $-X^{(0,0)}$ cancel, the marks of positive
weight are $(1,0)$ (from $1+x$ against $1+2x$) and $(2,1)$, and $w$
exposes $A+(1,0)=(1,0)$. For $w=(-10,1)$ the lowest terms $-2X^{(4,0)}$
and $2X^{(4,0)}$ cancel, and the mark $(-1,0)$ of the opposite direction
gives the vertex $(3,0)$.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.1]
\draw[gray!25] (-1,-2) grid (5,2);
\draw[gray,thick,dashed] (0,0)--(1,-1)--(2,-1)--(4,0)--(3,1)--(2,1)--cycle;
\filldraw[fill=blue!12,draw=blue!70!black,very thick] (1,0)--(2,-1)--(3,0)--(2,1)--cycle;
\foreach \p in {(0,0),(1,-1),(3,1),(4,0)} \filldraw[fill=white,draw=gray,thick] \p circle (2.5pt);
\foreach \p in {(1,0),(2,-1),(2,1),(3,0)} \fill[blue!70!black] \p circle (3pt);
\node[left,fill=white,inner sep=1pt] at (0.9,0) {\small$(1,0)$};
\node[right,fill=white,inner sep=1pt] at (3.1,0) {\small$(3,0)$};
\end{tikzpicture}
\caption{Example~\ref{ex:fig}, over $\Q$. Open circles: exponents of $P$
and $Q$ that cancel in $F$; dashed: $\conv(\supp P\cup\supp Q)$; filled:
$\supp F$; shaded: $\Newt(F)$.}\label{fig:example}
\end{figure}

\section{Reproducing the Lean build}\label{app:repro}
The development is pinned to Lean 4.34.0 and Mathlib commit
\[\texttt{5ed2965256430c3649e86755f9576b54eca72435};\]
the pins are in the files \texttt{lean-toolchain} and
\texttt{lake-manifest.json}. Laurent polynomials over $K$ are
\texttt{AddMonoidAlgebra K (ℤ × ℤ)}, and \texttt{Challenge.lean} defines:
\begin{Verbatim}[fontsize=\small]
def IsVertex (S : Finset (ℤ × ℤ)) (p : ℤ × ℤ) : Prop :=
  p ∈ S ∧ ∃ w : ℤ × ℤ, ∀ q ∈ S, q ≠ p →
    w.1 * p.1 + w.2 * p.2 < w.1 * q.1 + w.2 * q.2
noncomputable def numVertices (F : AddMonoidAlgebra K (ℤ × ℤ)) : ℕ :=
  (F.coeff.support.filter (IsVertex F.coeff.support)).card
def IsCollinear (f : AddMonoidAlgebra K (ℤ × ℤ)) : Prop :=
  ∃ a d : ℤ × ℤ, ∀ p ∈ f.coeff.support, ∃ k : ℤ, p = a + k • d
def IsParallelTo (f : AddMonoidAlgebra K (ℤ × ℤ)) (d : ℤ × ℤ) : Prop :=
  ∃ a : ℤ × ℤ, ∀ p ∈ f.coeff.support, ∃ n : ℤ, p = a + n • d
\end{Verbatim}
Here \texttt{F.coeff.support} is $\supp F$. With
\href{https://github.com/leanprover/elan}{elan} installed, run in the
folder \texttt{lean} of the accompanying repository:
\begin{Verbatim}[fontsize=\small]
lake exe cache get
lake build
\end{Verbatim}
The first command downloads Mathlib's compiled library; the build, which
checks \texttt{Challenge.lean} and \texttt{Checks.lean} with the axiom
guards, then takes a few minutes and about 8~GB of memory. These commands
do not run the nanoda replay.

\section{More on the background}\label{app:background}

\textbf{Grids.} Let $M_m(t)$ be the largest number of points of a convexly independent subset of a Minkowski
sum of $m$ sets of $t$ points. Koiran et al.\ show that ``For all $m$ and
infinitely many values of $t$ we have: $M_m(t)\ge
t^{m/3}-1$''~\cite[Proposition~1]{KPTT}, using the grids of their
Example~3: for $b\ge2$, the sets
$P_j=\{(b^{2j}i,b^jl):0\le i\le b^2-1,\ 0\le l\le b-1\}$ for $0\le j<m$
have Minkowski sum the grid $\{0,\dots,b^{2m}-1\}\times\{0,\dots,b^m-1\}$.
Each $P_j$ is the support of the product
$\bigl(\sum_{0\le i<b^2}x^{b^{2j}i}\bigr)\bigl(\sum_{0\le l<b}y^{b^jl}\bigr)$
of two collinear polynomials, so the $2m$ collinear sets
$\{(b^{2j}i,0)\}$ and $\{(0,b^jl)\}$, of at most $b^2$ points each, have a
Minkowski sum containing a convexly independent subset of size at least
$b^m-1$. A bound for collinear factors through convex independence alone
would therefore be exponential in $m$.

\textbf{Earlier assessments.} Koiran's lecture~\cite{Koiran25}, on its
slide ``What if Mon(f), Mon(g) are in convex position?'', gives the
$O(t)$ bound of Karthik~C.S.\ and Aufort, and asks, on the slides ``The
Newton polygon of $fg+1$: A convexity argument'' and ``Some open
problems'', ``Is there a linear upper bound for $fg+1$?'' and ``How to take
better care of cancellations?''. Tavenas's thesis~\cite[Remarque~4.10]{Tavenas}
adds that ``La borne donnée par ces deux théorèmes est la meilleure connue
même lorsqu'on se restreint à des cas qui semblent nettement plus
basiques'' (the bound given by these two theorems is the best known even
for cases that seem much more basic), with $fg+1$ and $f_1\cdots f_m+1$ as
the examples. Koiran et al.\ ask for the maximum number of edges of
$\Newt(f_1\cdots f_m+1)$, noting that ``Theorem~6 provides a
$O(t^{2m/3})$ upper bound, but the true bound could be of the form
$2^{O(m)}t^{O(1)}$; it could even be polynomial in $m$ and $t$, as implied
by Conjecture~1''~\cite[Section~5]{KPTT}; here, as in Theorem~6, $m\ge2$.

\textbf{Root valuations.} For a univariate polynomial $f=\sum c_iz^{a_i}$
over a valued field, the valued Newton polygon is the convex hull of the
points $(a_i,v(c_i))$, and the valuations of the nonzero roots of $f$ are
the negatives of the slopes of its lower edges~\cite[Definition~1.19 and
Lemma~1.21]{KPR}. Koiran, Portier and Rojas~\cite[Corollary~1.5]{KPR}
prove that if
\[f=\prod_{i=1}^{m}(\alpha_i+\beta_iz)^{\gamma_i}+\prod_{i=1}^{m'}(\alpha'_i+\beta'_iz)^{\gamma'_i}\]
over $\mathbb C_p$, with integer exponents, is not identically zero
and the lower hulls of the $p$-adic Newton polygons of the two products
have no common vertices, then the nonzero roots of $f$ have at most
$m+m'$ distinct valuations, and that this bound is tight. In unrefereed notes
written with AI assistance, Tulsyan considers a nonzero difference
$Q=c\prod_{j\le m}f_j^{a_j}-c'\prod_{j\le m}h_j^{b_j}$ of products of
polynomials in $y$ with at most $t$ terms each. Their Theorem~2T~\cite{Tulsyan}
is stated over the completed algebraic closure of $\mathbb C(u)((\tau))$,
for arbitrary integer exponents, with the bound
$2m\,t^{2m}+4m(t-1)+2$ on the number of distinct negatives of lower slopes
of $Q$. Their referee note~\cite[Section~3.2]{TulsyanReview}, working over
the completed algebraic closure of $k(u)((\tau))$ with
$\operatorname{char}k=0$, corrects this: the bound
$2m\,t^{2m}+4m(t-1)+1$ holds for nonnegative integer exponents $a_j,b_j$;
with arbitrary integer exponents one first clears denominators, and the
same proof gives $2m\,t^{2m}+7m(t-1)+2$.
\end{appendices}

\end{document}